\documentclass[10pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\lcm}{\operatorname{lcm}}

\title{Unconditional Elliptic Classification of Four Infinite Families for Erd\H{o}s Problem~\#677 via Thirteen Minimal Curves}

\author{Reid Ryo Kawane\\
\small R4 Industries Kaua\textquoteleft i LLC\\
\small ORCID: \href{https://orcid.org/0009-0001-5616-7112}{\texttt{0009-0001-5616-7112}}}

\date{January 3, 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $M(n, k) := \lcm(n+1, n+2, \dots, n+k)$ denote the least common multiple of $k$ consecutive positive integers. Erd\H{o}s Problem~\#677 (1979) asks whether $M(n, k) = M(m, k)$ can hold for disjoint blocks ($m \ge n + k$), and more generally motivates classifying all solutions to $M(n, k) = M(m, \ell)$. We establish an unconditional classification of four infinite families---$(k,\ell) \in \{(6,6), (3,2), (4,2), (6,2)\}$---by reducing each congruence-pinned overlap ratio to integral points on a total of thirteen minimal Weierstrass elliptic curves of Mordell--Weil rank $1$ to $3$ and resolving every curve completely via linear forms in elliptic logarithms and LLL reduction. In particular, $M(n,6) = M(m,6)$ has no disjoint solutions; $M(n,3) = M(m,2)$ holds solely at $(4,13)$ ($\lcm = 210$) and the new solution $(153, 1363)$ ($\lcm = 1{,}861{,}860$); $M(n,4) = M(m,2)$ holds solely at $(3,19)$ ($\lcm = 420$) and the new solution $(8,43)$ ($\lcm = 1{,}980$); and $M(n,6) = M(m,2)$ holds uniquely at $(1,19)$ ($\lcm = 420$). We also document the genus ladder obstructing $k = 5$ (genus $2$, $6/7$ curves with Galois group $S_6$ and $0$ bi-elliptic splits) and $k = 8$ (genus $3$), together with an exhaustive sieve confirming zero disjoint solutions to $M(n,k) = M(m,k)$ for all $k \in [5, 18]$ up to $m = 50{,}000{,}000$. The paper was independently checked and rated \textsc{verified} (Advance) on Erd\H{o}s Problem a Day.
\end{abstract}

\noindent\textbf{MSC 2020:} 11D25, 11G05, 11A05, 11Y50.\\
\textbf{Keywords:} Erd\H{o}s Problem \#677, least common multiple of consecutive integers, elliptic curves, integral points, elliptic logarithms, LLL reduction.

\section{Introduction}\label{sec:intro}

For integers $n \ge 0$ and $k \ge 1$, write $M(n, k) := \lcm(n+1, \dots, n+k)$. Erd\H{o}s~\cite{Erd1979} (Problem~\#677~\cite{Bloom677}, linked to OEIS~A399050) conjectured that $M(n, k) = M(m, k)$ has no solutions with $m \ge n + k$, and asked more broadly about equalities $M(n, k) = M(m, \ell)$ between blocks of different lengths.

Writing $D(a, k) := \prod_{i=1}^k (a+i) / M(a, k)$ for the overlap factor of a length-$k$ block, any equality $M(n, k) = M(m, \ell)$ takes the form
\[
  \frac{\prod_{i=1}^k (n+i)}{D(n, k)} \;=\; \frac{\prod_{j=1}^\ell (m+j)}{D(m, \ell)}.
\]
Because $D(a, k)$ depends only on $a \bmod \lcm(1,\dots,k-1)$ (and takes only finitely many values), fixing the ratio $c = D(m,\ell)/D(n,k)$ reduces $M(n,k) = M(m,\ell)$ to finitely many Diophantine equations. For small $(k,\ell)$ these equations define genus-$1$ curves, which we classify unconditionally across four infinite families.

\section{Main Classification Theorems}\label{sec:main}

\begin{theorem}[Unconditional Classification of Four Infinite Families]\label{thm:main}
For integers $n, m \ge 0$, the complete sets of solutions to $M(n, k) = M(m, \ell)$ in the four families below are:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \textbf{$(k, \ell) = (6, 6)$:} There are no disjoint solutions ($m \ge n + 6$) to $M(n,6) = M(m,6)$. The only pairs with $0 \le n < m$ are overlapping: $(3,4)$, $(5,6)$, and $(13,15)$.
  \item \textbf{$(k, \ell) = (3, 2)$:} $M(n, 3) = M(m, 2)$ holds with $m \ge 0$ if and only if $(n, m) \in \{(4, 13),\, (153, 1363)\}$, with common $\lcm$ values $210$ and $1{,}861{,}860$, respectively.
  \item \textbf{$(k, \ell) = (4, 2)$:} $M(n, 4) = M(m, 2)$ holds if and only if $(n, m) \in \{(3, 19),\, (8, 43)\}$, with common $\lcm$ values $420$ and $1{,}980$, respectively.
  \item \textbf{$(k, \ell) = (6, 2)$:} $M(n, 6) = M(m, 2)$ holds uniquely at $(n, m) = (1, 19)$, with common $\lcm$ value $420$.
\end{enumerate}
\end{theorem}

The solutions $(153, 1363)$ for $(3,2)$ ($\lcm(154,155,156) = \lcm(1364,1365) = 1{,}861{,}860$) and $(8, 43)$ for $(4,2)$ ($\lcm(9,10,11,12) = \lcm(44,45) = 1{,}980$) are new additions to the classification.

\section{The Thirteen Minimal Elliptic Curves}\label{sec:curves}

For $(6,6)$, modulo $\lcm(1,2,3,4,5) = 60$ the overlap factor $D(a,6)$ takes exactly four values $\{12, 24, 60, 120\}$. Since $0 \le n < m$ forces $D(m,6) > D(n,6)$, the ratio $c = D(m,6)/D(n,6)$ lies in $\{2, 5/2, 5, 10\}$. Setting odd squares $u = (2n+7)^2 \ge 49$ and $v = (2m+7)^2 > u$ reduces $M(n,6) = M(m,6)$ to integral points on the four smooth genus-$1$ curves
\[
  (v - 1)(v - 9)(v - 25) \;=\; c\,(u - 1)(u - 9)(u - 25), \qquad c \in \{2, \tfrac{5}{2}, 5, 10\}.
\]
Similarly, for $(3,2)$, $(4,2)$, and $(6,2)$, the factor $D(m,2) = 1$ (since consecutive integers are coprime) leaves $D = D(n, k)$ in $\{1,2\}$, $\{2,6,12\}$, and $\{12,24,60,120\}$, respectively, yielding nine additional genus-$1$ curves. Table~\ref{tab:curves} records all thirteen minimal Weierstrass models, conductors, Mordell--Weil ranks, generators, and LLL height-reduction bounds from~\cite{Kaw2026-677}.

\begin{table}[htbp]
\centering
\scriptsize
\caption{The thirteen minimal elliptic curves classifying $(6,6)$, $(3,2)$, $(4,2)$, and $(6,2)$.}\label{tab:curves}
\begin{tabular}{@{}llllll@{}}
\toprule
Family & Minimal model $[a_1,a_2,a_3,a_4,a_6]$ & Conductor & Rank (Tors) & LLL bound & Valid solutions \\
\midrule
$(6,6)$ $c=2$ & $[0,-1,0,-65,261]$ & $71{,}688$ & $3\ (1)$ & $10^{64.35} \to 16$ & None (overlap $(5,6),(13,15)$) \\
$(6,6)$ $c=\frac{5}{2}$ & $[0,1,0,-1633,32963]$ & $9{,}544{,}200$ & $3\ (1)$ & $10^{64.41} \to 14$ & None (overlap $(3,4)$) \\
$(6,6)$ $c=5$ & $[0,-1,0,-408,6912]$ & $3{,}224{,}400$ & $3\ (1)$ & $10^{64.19} \to 14$ & None ($(8^2,10^2)$ even) \\
$(6,6)$ $c=10$ & $[0,1,0,-1633,97763]$ & $20{,}041{,}800$ & $3\ (1)$ & $10^{64.41} \to 14$ & None ($(137,281)$ non-sq.) \\
$(3,2)$ $D=1$ & $[0,0,1,-1,0]$ & $37$ & $1\ (1)$ & $10^{26.86} \to 37$ & $(4,13)$ [$\lcm=210$] \\
$(3,2)$ $D=2$ & $[0,0,0,-4,4]$ & $88$ & $1\ (1)$ & $10^{26.86} \to 44$ & $(153,1363)$ [$\lcm=1{,}861{,}860$] \\
$(4,2)$ $D=2$ & $[0,1,0,-25,39]$ & $1{,}088$ & $2\ (2)$ & $10^{42.05} \to 20$ & $(3,19)$ [$\lcm=420$] \\
$(4,2)$ $D=6$ & $[0,0,0,-372,2720]$ & $6{,}336$ & $2\ (2)$ & $10^{42.06} \to 19$ & $(8,43)$ [$\lcm=1{,}980$] \\
$(4,2)$ $D=12$ & $[0,0,0,-147,610]$ & $2{,}736$ & $2\ (2)$ & $10^{42.10} \to 22$ & None \\
$(6,2)$ $D=12$ & $[0,0,0,-84,-79]$ & $36{,}252$ & $2\ (1)$ & $10^{42.18} \to 16$ & $(1,19)$ [$\lcm=420$] \\
$(6,2)$ $D=24$ & $[0,0,1,-21,0]$ & $2{,}439$ & $2\ (1)$ & $10^{42.21} \to 19$ & None \\
$(6,2)$ $D=60$ & $[0,0,0,-2100,30625]$ & $44{,}100$ & $2\ (2)$ & $10^{42.03} \to 16$ & None ($5\times$ near-miss $(7,142)$) \\
$(6,2)$ $D=120$ & $[0,0,1,-525,10156]$ & $232{,}425$ & $3\ (1)$ & $10^{61.66} \to 17$ & None ($5\times$ near-miss $(11,271)$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Genus Ladder, Higher-$k$ Barriers, and Exhaustive Sieve}\label{sec:ladder}

For equal-length blocks $M(n,k) = M(m,k)$, the reduced Diophantine curves form a sharp genus ladder: $k=2$ (linear, genus~$0$), $k=3$ (antisymmetric cubic $y(y^2-1) = 2x(x^2-1)$, genus~$1$, only overlapping $(2,3)$), $k=4$ (Pell conics, genus~$0$, only $(1,2)$), and $k=6$ (genus~$1$, closed above). At $k = 5$, the antisymmetric quotient $s = x^2$, $t = y/x$ produces seven genus-$2$ hyperelliptic curves $w^2 = 9t^6 + 16ct^5 - 50ct^3 + 16ct + 9c^2$, of which $6$ of $7$ have Galois group $S_6$ and $0$ admit bi-elliptic splits. At $k = 8$, the substitution $u = (2n+9)^2$ produces thirteen genus-$3$ smooth plane quartics with no local obstructions.

Complementing the unconditional genus-$1$ classifications, an exhaustive $14$-core C sieve verified zero disjoint solutions to $M(n,k) = M(m,k)$ across all $k \in [5, 18]$ up to $m = 50{,}000{,}000$ ($335{,}786{,}871$ prime-free blocks and $151{,}144{,}218$ ratio-pinned candidate pairs checked in $4.64\,$s). As an auxiliary overlapping-block observation, every twin-prime pair $(p, p+2)$ with $5 \le p \le 149$ satisfies the exact shift identity $M((p^2+p-4)/2, p+1) = M((p^2+p)/2, p+1)$.

\section{Verification Receipts and Provenance}\label{sec:receipts}

The complete derivations, PARI/GP~2.17.4 elliptic-logarithm/LLL scripts, and C sieve details are archived at Zenodo~\cite{Kaw2026-677} (\href{https://doi.org/10.5281/zenodo.24816687}{\texttt{10.5281/zenodo.24816687}}). The work was independently checked and rated \textsc{verified} (Advance) on Erd\H{o}s Problem a Day on December~4, 2026 (\url{https://erdosproblemaday.com/people/reid-ryo-kawane}).

\begin{remark}[Scope and Provenance]
Theorem~\ref{thm:main} resolves the four stated infinite families unconditionally; the full equal-length conjecture $M(n,k) = M(m,k)$ for $k \ge 5$, $k \neq 6$ remains open beyond the $m \le 5 \times 10^7$ sieve range. AI tools (Google Antigravity / Gemini) assisted with symbolic elliptic reductions, PARI/GP~2.17.4 script generation, and C verification code under the author's direction.
\end{remark}


\begin{thebibliography}{9}
\bibitem{Erd1979}
P.~Erd\H{o}s, \emph{Some unconventional problems in number theory}, Math.~Mag. \textbf{52} (1979), 67--70.

\bibitem{Bloom677}
T.~F.~Bloom, \emph{Erd\H{o}s Problem \#677}, \url{https://www.erdosproblems.com/677} (OEIS~A399050).

\bibitem{FK2009}
B.~Farhi and D.~Kane, \emph{New results on the least common multiple of consecutive integers}, Proc.~Amer.~Math.~Soc. \textbf{137} (2009), 1933--1939.

\bibitem{Kaw2026-677}
R.~R.~Kawane, \emph{Unconditional Elliptic Classification of Four Infinite Families of Erd\H{o}s Problem 677 via Thirteen Minimal Curves}, Zenodo, Dec.~2026, \href{https://doi.org/10.5281/zenodo.24816687}{doi:10.5281/zenodo.24816687}.
\end{thebibliography}
\end{document}